\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Curvature coupling against an unknown static potential:\\Complete delayed response and finite scalar compression}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{26 December 2026 (Revision 6)}
\begin{document}
\maketitle
\begin{abstract}
In a known four-dimensional spatially flat FLRW geometry, we study calibrated retarded scalar-field responses for the curvature coupling $c=\xi-1/6$ against an unknown bounded smooth static spatial potential. Exact temporal shaping cancels the first-order static contribution without spatial derivative bounds. At fixed nonzero coupling difference the sharp single-window contrast is $T^5$ at a nonzero curvature derivative; two separated epochs have sharp $T^4$ contrast. Swapped responses near a turning point give a constructive sufficient weak-coupling precision scale $|c|^{9/4}$.
For arbitrarily small coupling differences, the complete local response distance is bounded below by order $|\Delta c|T^5$; the same order holds for the entire late response of one fixed strictly earlier compact source, with matching upper bounds when the constant shift is legal. Predetermined delayed menus with $D=O((1+1/(gT))^2)$ scalar tests suffice for coupling accuracy $g$ at per-test error of order $gT^5/\sqrt D$; a larger sphere net gives linear fixed-window precision.
In contrast, at a fixed window every single delayed scalar test admits an exact alias of distinct couplings using only legal constant static potentials. For every finite menu size an open dense set of fixed menus has exact nonlinear aliases, by full static sensitivity rank at an interior background. Every pair of fixed delayed scalar tests likewise admits an exact alias of distinct interior couplings, including persistent rank-one and rank-zero cases. At sufficiently short fixed windows (where the squared scale factor is strictly monotone), resonant high-spatial-frequency static variations of the exact retarded inverse force all time moments of the deficient-rank combination to vanish, giving curvature-column inclusion and a nonlinear implicit-function construction. The all-rank mixed-minor argument extends this obstruction to every finite fixed delayed scalar menu, with a simultaneous exact alias at different legal interior couplings even at persistent deficient rank. No uniform alias gap, optimal gap-dependent cardinality or noisy query-count lower bound is asserted. Large positive static mass screens the entire response without a scale prior. All results concern calibrated linear response with known geometry, not a detector implementation.
\end{abstract}

\section{Observation class and context}
The field is a real scalar on a fixed spatially flat FLRW geometry in conformal time, with positive smooth scale factor \(a(t)\) and curvature convention \(R=6a''/a^3\). On a compact time interval the operator is
\[
 P=\Box_g+m^2+\xi R(t)+V(x),\qquad
 L_{c,U}=\partial_t^2-\Delta+a(t)^2[U(x)+cR(t)],
 \quad c=\xi-\tfrac16,\quad U=m^2+V .
\]
The second formula acts on the conformally rescaled field \(\psi=a\phi\). We assume \(U\) real smooth and static with \(\norm{U}_\infty\le M\), but no bounds on its spatial derivatives. The coupling is in a fixed bounded interval. Since arbitrary spacetime-dependent potentials can cancel \(cR\) exactly, the question concerns a real restriction on the nuisance class, not identifiability from a scalar field without physical priors. Constant \(R\) gives precisely such a cloak within the static class when allowed by its scale bound.

Take the active scalar \(\mathcal R_{c,U}(f,J)=\langle f,G_{c,U}^{\rm ret}J\rangle\) with real compact smooth source and test and \(\norm{J}_2,\norm{f}_2\le1\) in flat conformal \(L^2\). In the physical covariant equation and pairing the corresponding functions are \(J_g=a^{-3}J\), \(f_g=a^{-3}f\); their physical norms squared are \(\int a^{-2}|J|^2\) and \(\int a^{-2}|f|^2\). Thus these norms are uniformly equivalent on the fixed compact time range. The retarded response is state-independent for a linear field (source translation or commutator). An on/off protocol requires the same unknown input or a true calibrated source derivative; independently varying input states are not assumed cancellable. The source and detector smearing may overlap in time, allowing response integrated while the drive acts. The earlier fixed-menu arguments use overlap; Section~\ref{sec:delayed} separately treats strictly delayed linear response, not a detector apparatus.

Local quantum-field measurement schemes are developed in \cite{FV}; the present susceptibility is a restricted linear observable model, not a derivation of an arbitrary detector scattering instrument. Wave inverse-potential problems use actual solution restrictions or full wave measurements \cite{WaveSingle,WaveDeriv}. We distinguish scalar pairings with unit norms and explicit small-time resolution from complete local response access. Both the attainable separation and adversarial operator-norm counterexample must be assessed with those same resources; Sections~\ref{sec:scalarlimits} and \ref{sec:double-scalar} and \ref{sec:all-finite} address exact identification by fixed delayed scalar compression.

\section{Exact shaping identity}
Let \(P_0=\partial_t^2-\Delta\), \(W=a^2(U+cR)\), and \(G_W\) the retarded solution operator for \(P_0+W\) restricted to a slab of length \(T\), with zero past data for the driven perturbation. On \(L^2\) of the full slab,
\[
 \norm{G_0}\le T^2/2,\qquad
 \norm{G_W}\le \frac{T^2}{2(1-KT^2/2)},\quad K=\norm{W}_\infty,\quad KT^2/2<1.
\]
The Fourier multiplier \(\sin(t|D|)/|D|\) has operator norm at most \(t\), and temporal Young's inequality gives the first estimate. The resolvent identity gives the second. Both bounds hold also for the advanced operator.

For compact \(u,v\) inside the slab, choose \(J=P_0u,f=P_0v\). Retarded uniqueness implies \(G_W P_0u=u-G_WWu\), and partial integration with the compact test gives
\begin{equation}
 \langle P_0v,G_W P_0u\rangle
 -\langle v,P_0u\rangle=-\langle v,Wu\rangle+
 \langle v,WG_WWu\rangle.\label{eq:identity}
\end{equation}
This exact identity allows shaping the \emph{actual} free driven field instead of assuming separability of the physical Green kernel. Its last term has absolute bound
\[
 \norm{u}\norm{v}\frac{K^2T^2}{2(1-KT^2/2)}.
\]
This is a controlled small-window expansion for any fixed bounded \(c,U\), not an assumption of infinitesimal coupling or a derivative expansion of \(U\).

\section{One compact scalar: sharp single-window scale}
Freeze \(R'(t_0)\ne0\) and fixed smooth real profiles \(h\in C_c^\infty((1/4,3/4))\) and \(\varphi\in C_c^\infty(B(0,1/8))\), both normalized in \(L^2\). Write \(s=(t-t_0)/T,y=(x-x_0)/T\), \(\mu=\int s h(s)^2\,ds\), \(m_2=\int(s-\mu)^2 h(s)^2\,ds>0\). Define the smooth compact functions
\[
 u_T=T^{-2}a(t)^{-1}h(s)\varphi(y),\qquad
 v_T=T^{-2}a(t)^{-1}(s-\mu)h(s)\varphi(y).
\]
They lie in the conformal causal diamond between \((t_0,x_0)\) and \((t_0+T,x_0)\), not merely in an unbounded slab. Their norms are uniformly bounded above and below. Scaling the wave derivatives gives \(N_T=\norm{P_0u_T}\norm{P_0v_T}=O(T^{-4})\); the free inverse bound and nonzero \(u_T,v_T\) give the matching lower order. The physical query uses the normalized source and readout in \eqref{eq:identity}. The exact linear term is
\begin{align}
 \langle v_T,Wu_T\rangle
 &=\iint(s-\mu)h(s)^2\varphi(y)^2[U(x_0+Ty)+cR(t_0+Ts)]\,ds\,dy\\
 &=cD_T,\qquad
 D_T=\int(s-\mu)h(s)^2R(t_0+Ts)\,ds
 =R'(t_0)m_2T+O(T^2).
 \label{eq:contrast}
\end{align}
No temporal freezing of the nuisance occurs; its cancellation is pointwise in space inside the temporal integral even if \(U\) has arbitrarily rapid bounded spatial variation.

\begin{theorem}\label{th:one}
Compare \(c=0\) and any fixed \(0<|c|\le C_0\), each with unknown \(\norm{U}_\infty\le M\); fix \(R'(t_0)\ne0\). At sufficiently small \(T\) the above single scalar has uniform separation \(\Omega(|c|T^5)\) between the hypotheses. More explicitly, with a common \(K\) bounding both potentials and \(KT^2/2\le1/2\), it suffices to take \(T\) at most a fixed positive constant times \(|c|/K^2\), as well as sufficiently small for \eqref{eq:contrast}. If the nuisance class contains the two constant values \(\pm cR(t_0)/2\), the whole unit-norm response operator admits a legal pair with difference \(O(|c|T^5)\). Thus the short-window fixed-\(c\) precision law is sharp in this class.
\end{theorem}

\begin{proof}
Subtract the known free baseline in \eqref{eq:identity}, and divide by \(N_T\). The result is \(z_T=(-cD_T+e_W)/N_T\) with \(|e_W|\le C K^2T^2\) uniformly in \(U\). For all choices of nuisance in the two hypotheses the gap is at least \((|c|\,|D_T|-2C K^2T^2)/N_T\). The asserted condition gives the lower bound. Absolute symmetric adversarial error less than half the gap permits uniform classification. For a composite alternative \(c_0\le |c|\le C_0\) use \(c_0\) in the sufficient window condition.

For the converse take \(U=-cR(t_0)/2\) in the alternative and \(U'=cR(t_0)/2\) in the null. Their potential difference is exactly \(c a^2(t)(R(t)-R(t_0))=O(|c|T)\) on the slab. The resolvent identity \(G_1-G_0=-G_0(W_1-W_0)G_1\), with the small-\(T\) operator bounds, gives \(\norm{G_1-G_0}\le C|c|T^5\) on the entire spatial slab. In particular all unit-norm scalar queries on the diamond, including adaptive choices, obey this upper bound on the difference. With adversarial error at least half this bound one common response is consistent with both hypotheses on every query.
\end{proof}
Inverting the one scalar gives a sufficient error bound \(O(\varepsilon/T^5+K^2T)\) for estimating \(c\) (geometry held fixed). Neither that upper error bound nor Theorem \ref{th:one} establishes a minimax sampling bound under stochastic error. The converse requires the stated nuisance shift margin; a smaller nuisance class can admit a simpler constant-offset discrimination.
\section{Temporal access at two separated epochs}
Take two fixed times \(t_1,t_2\) with \(R(t_1)\ne R(t_2)\) and separately query the two corresponding shrinking diamonds of size \(T\), centered at the same spatial location. At each use
\[
 u_i=v_i=T^{-2}a(t)^{-1}h((t-t_i)/T)\varphi((x-x_0)/T),\quad N_i=\norm{P_0u_i}^2 .
\]
Retain the two separately normalized responses; take their baseline-subtracted difference after multiplying each by \(N_i\), then divide by \(N_1+N_2\). This gives total coefficient absolute sum one on scalar queries, so the combined error is bounded by the individual absolute error cap. The \(U\) integrals now cancel exactly since the spatial shaping is identical and the temporal weights are normalized. The nonstationary curvature part is
\[
 -\frac{c}{N_1+N_2}\int h(s)^2
 \big[R(t_2+Ts)-R(t_1+Ts)\big]\,ds.
\]
The remainder is \(O(K^2T^6)\). Since \(N_i=\Theta(T^{-4})\), the signal is \(\Theta(|c|T^4)\) and yields uniform gap of the same order when \(T^2\) is sufficiently small compared to \(|c|/K^2\). Conversely, choose \(U=0\) for both hypotheses, so their potential difference is \(cq\); the same resolvent bound at either epoch gives \(O(|c|T^4)\) for the complete local slab operators. Hence the two-epoch order is sharp for independently queried short slabs.

The two-window access law thus differs by a full power of \(T\) from the one-window local curvature derivative law. It does not bound a long-duration query across both times; that is a different resource. It is also distinct from one readout with longer support. No equivalent spatial homogeneity of the unknown \(U\) has been assumed.
\section{Symmetry-assisted weak coupling near a turning point}
For weak \(c\) the sufficient \(T=O(|c|/K^2)\) in Theorem \ref{th:one} can suppress the measurable signal severely. We now allow a second scalar in the same symmetric diamond, not a second epoch. Center at conformal time zero, take even \(h\) supported in \((-1/4,1/4)\), and use \(u=T^{-2}a^{-1}h(t/T)\varphi(y)\), \(v=T^{-2}a^{-1}(t/T)h(t/T)\varphi(y)\). Average the two swapped retarded responses with sources \(P_0u,P_0v\), tests \(P_0v,P_0u\), each normalized by its respective norm. This equals the pairing with \(G_W^s=(G_W^{\rm ret}+G_W^{\rm adv})/2\) by adjointness; it does not require advanced signalling. Their norm products are the same, \(N_T=\Theta(T^{-4})\). The exact shaping identity gives
\[
\begin{aligned}
 N_T z^s&=-cD_T+e_W^s(u,v),\qquad e_W^s=\langle v,W G_W^s W u\rangle ,\\
 D_T&=\int s h(s)^2 R(Ts)\,ds=R'(0)\int s^2h(s)^2ds\,T+O(T^3).
\end{aligned}
\]
Assume \(R'(0)\ne0\). The unknown static spatial potential cancels as before.

Let \(a_e(t)=(a(t)+a(-t))/2\), \(W_e(t,x)=(W(t,x)+W(-t,x))/2\). Let \(u_e,v_e\) use \(a_e\) in the shaping functions. Time reflection \(P\) obeys \(P G^{\rm ret}_{W_e}P=G_{W_e}^{\rm adv}\), since it interchanges the two boundary conditions and preserves the even operator. The symmetrized solution operator and multiplication by \(W_e\) commute with \(P\), while \(u_e,v_e\) have opposite parity. Thus \(e_{W_e}^s(u_e,v_e)=0\) exactly, including all nuisance orders. The even test potential is a comparison operator, not a claim it is a physical FLRW curvature.

Suppose \(\norm{a-a_e}_\infty=O(T^k)\), with \(k=1\) generally and \(k=3\) at a smooth turning point \(a'(0)=0\). Then \(\norm{u-u_e}+\norm{v-v_e}=O(T^k)\), \(\norm{W-W_e}_\infty=O(M T^k+|c|T)\). For \(KT^2/2\le1/2\), both advanced and retarded resolvent identities give \(\norm{G_W^s-G_{W_e}^s}\le T^4\norm{W-W_e}_\infty\). Comparing the two quadratic errors term by term thus yields
\[
 |e_W^s|\le C(K^2T^{k+2}+K|c|T^3)
\]
where \(K\) may now be increased to a common bound proportional to \(1+M+C_0\) with geometry fixed. The null error is \(O(K^2T^{k+2})\) and the additional alternative error is relatively \(O(KT^2)\). Consequently uniform discrimination with fixed \(c_0\le|c|\le C_0\) holds with normalized gap \(\Omega(c_0T^5)\) when \(KT^2\) is sufficiently small and \(T^{k+1}\lesssim c_0/K^2\), with a sufficiently small geometry-dependent constant.

Choose \(T\) proportional to \(c_0^{1/(k+1)}\) for fixed \(K\). A sufficient precision scale is \(c_0^{7/2}\) at a generic center and \(c_0^{9/4}\) at a turning point, as against the basic single-scalar sufficient \(c_0^6\) selection and the basic two-epoch sufficient \(c_0^3\) selection. These are constructive sufficient weak-coupling exponents, not claims of global optimality or superiority over optimized other geometries. The turning-point assumption is physically consistent: \(a(t)=1+\gamma t^3\) locally, extended to a positive smooth scale factor, has \(R'(0)=36\gamma\) in our convention. The odd scale factor starts at cubic order while its curvature has a linear odd part. Exact evenness of the scale factor would instead force \(R'(0)=0\). The geometry and two swapped source/readout calibrations must be known.
\section{A uniform weak-coupling law for rich local access}
The single- and two-scalar constructions above use fixed probes. The shrinking window used to control their nuisance remainder is not an intrinsic requirement of the active response operator. Here we close its minimax precision law uniformly in the coupling difference, and make the stronger resource assumption quantitative. We use the entire bounded operator on a single small diamond initially, then exhibit two finite predetermined scalar menus. We do not infer that a fixed number of scalar observations has the same stability.

Let $D_T$ denote the diamond in Section~3 (in this section write $d_T$ for the scalar moment in \eqref{eq:contrast}). Define $A_i=1_{D_T}G_{c_i,U_i}^{\rm ret}1_{D_T}$ as an operator on real $L^2(D_T)$; the indicator denotes extension by zero and restriction, not a boundary condition. Let $|c_i|\le C_0$, $\norm{U_i}_\infty\le M$, and $R'(t_0)\ne0$. The same class is used at both hypotheses.

\begin{theorem}[Uniform local operator distance]\label{th:operator}
There are constants $k,K'>0$ and $T_*>0$ independent of $c_i,U_i$ such that for $0<T\le T_*$,
\[
 \norm{A_1-A_0}\ge k|c_1-c_0|T^5.
\]
If the class contains the constant shift pair $U_0=(c_1-c_0)R(t_0)/2$, $U_1=-U_0$, then there is a pair with $\norm{A_1-A_0}\le K'|c_1-c_0|T^5$. In particular the operator separation is sharp jointly as $T\downarrow0$ and $|c_1-c_0|\downarrow0$, and is linear in coupling at a fixed sufficiently small window. Two separate epochs with distinct curvature values analogously have joint sharp $|c_1-c_0|T^4$ distance, using the maximum of their local operator distances (upper bound requires only $U_i=0$ available).
\end{theorem}
\begin{proof}
Write $L_i=P_0+W_i$, $W_i=a^2(U_i+c_iR)$. For any compact real $u,v$ within the diamond, exact retarded uniqueness gives $G_i L_i u=u$ and $L_i G_i=I$ distributionally. Integration by parts against $v$ yields
\begin{equation}\label{eq:twosided}
 \langle L_0v,(A_1-A_0)L_1u\rangle
 =\langle L_0v,u\rangle-\langle v,L_1u\rangle
 =-\langle v,(W_1-W_0)u\rangle .
\end{equation}
All pairings are local; no data outside the diamond or unknown boundary condition is used. Choose $u_T,v_T$ as in Section~3. The last expression equals $-(c_1-c_0)d_T$ exactly, since the weight cancels every static difference $U_1-U_0$ pointwise in space. By \eqref{eq:contrast}, $|d_T|\ge k_1 T$. Both $\norm{L_i u_T},\norm{L_i v_T}\le C T^{-2}$ uniformly by bounded $W_i$; no spatial derivatives of the nuisance enter. Dividing by the product proves the estimate. These pair-dependent test functions are only witnesses of the operator metric, not claimed a known single preassigned query. The legal shift and resolvent bound used in Theorem~\ref{th:one} work jointly in both parameters, without a lower bound on their difference. For separate epochs apply \eqref{eq:twosided} with $u_i=v_i$ from Section~4, and subtract the unnormalized right hand sides across epochs; at least one has absolute magnitude at least half the nonzero curvature difference times $|c_1-c_0|$ for small $T$. The products on both epochs are uniformly $O(T^{-4})$. The upper bound uses the resolvent identity at each epoch with zero static potentials.
\end{proof}

For the finite menu result fix an accuracy target $g>0$ in coupling, and use the same symbol $T$ for the window duration. The following construction is purely an access theorem, not a computationally efficient inverse algorithm. It demonstrates which additional measurements remove the nonlinear nuisance bias of fixed small menus. Constants depend only on the fixed profiles, geometry and bounds $M,C_0$.

\begin{theorem}[Predetermined finite scalar menus]\label{th:menu}
Assume the hypotheses of Theorem~\ref{th:operator}. For each $0<T\le T_*$ and $0<g\le 2C_0$ there is a real smooth compact probe subspace of dimension
\[
 D\le C\big(1+T/g\big)^{3/2}
\]
in the diamond (for increased fixed $C$), such that whenever $|c_1-c_0|\ge g$, the compression of $A_1-A_0$ to this subspace has norm at least $k_2|c_1-c_0|T^5$. Consequently:
\begin{enumerate}
\item a predetermined menu of at most $D^2$ scalar response queries certifies every coupling difference at least $g$ under absolute error at most $k_3gT^5/D$ per query;
\item a predetermined menu of at most $9^{2D}$ scalar queries certifies such differences under absolute error at most $k_4gT^5$ per query.
\end{enumerate}
All source and readout profiles are real, smooth, supported strictly inside the same diamond and separately unit normalized. The first cost is polynomial in $1/g$ with fixed $T$; the second trades a potentially large number of queries for linear absolute precision. In the rich-access precision sense this last order is optimal by Theorem~\ref{th:operator}; no optimal cardinality is asserted.
\end{theorem}
\begin{proof}
We prove the finite-dimensional approximation uniformly even when $U_i$ oscillates on arbitrarily short spatial scales. Change unitarily to the dimensionless coordinates $s,y$ of Section~3, so that $A_i=T^2\widetilde A_i$ under conjugation and
\[
 \widetilde L_i=P+T^2 a(t_0+Ts)^2[U_i(x_0+Ty)+c_iR(t_0+Ts)],\qquad
 P=\partial_s^2-\Delta_y .
\]
Use $u=a^{-1}h\varphi$ and $v=a^{-1}(s-\mu)h\varphi$ on the unit diamond. Set $J=\widetilde L_1u$ and $F=\widetilde L_0v$. Their norms are bounded by a fixed constant $B$, and by \eqref{eq:twosided},
\[
 |\langle F,(\widetilde A_1-\widetilde A_0)J\rangle|\ge k_1|c_1-c_0|T^3.
\]
Only the static-potential terms of $J,F$ are unknown; they have the forms $T^2 p(s)q_i(y)$ with $p=ah$ or $a(s-\mu)h$, and $q_i=U_i(x_0+Ty)\varphi(y)$. Each $p$ is smooth with uniformly bounded time derivatives, supported away from the ends. Take a fixed interior spatial cube containing $\operatorname{supp}\varphi$ and small enough to lie within the diamond throughout the time supports. Subdivide it into cubes of side $\ell$ (up to a fixed comparable rounding), and let $E_\ell$ be their discontinuous piecewise-affine space, extended by zero outside. Its orthogonal projection $\Pi_\ell$ has rank $O(\ell^{-3})$. Uniformly for $q_i$ supported in the cube,
\[
 \norm{(I-\Pi_\ell)q_i}_{H^{-2}(\mathbb R^3)}
 \le C\ell^2\norm{q_i}_2.
\]
Indeed for every global $H^2$ test, on each small cube subtract an affine function with matching average and average gradient. Two Poincar\'e inequalities give the $L^2$ residual bounded by $C\ell^2$ times the $L^2$ Hessian there. Orthogonality to affine functions and Cauchy--Schwarz over the disjoint cells prove the claimed dual estimate.

For a product $p(s)r(y)$ of this kind,
\[
 \norm{\widetilde G_{\rm free}^{\rm ret}(p r)}_{L^2((0,1)\times\mathbb R^3)}
 \le C_p\norm{r}_{H^{-2}},
\]
and likewise advanced. For spatial Fourier frequency $k$, the retarded multiplier is $\int_0^s \sin((s-\tau)|k|)p(\tau)/|k|\,d\tau$. At $|k|\ge1$ integrate once against the derivative of the cosine; its absolute value is bounded by $(\norm p_\infty+\norm{p'}_1)/|k|^2$ because $p$ vanishes at the initial end. At $|k|\le1$ use the bounded time convolution. Advanced uses the terminal end. Plancherel proves the estimate. The scaled potential has norm $O(T^2)$; the bounded inverse $(I+\widetilde G_{\rm free}\widetilde W_i)^{-1}$ on the full slab, for either causal orientation, preserves the same bound for $\widetilde G_i$. This argument uses time smoothness of the shaped source, not spatial smoothness of $U_i$ or that of its projection.

Let $J_\ell,F_\ell$ replace $q_i$ by $\Pi_\ell q_i$ in the unknown terms of $J,F$; their norms remain at most a fixed $B$ (increase $B$ if necessary). For $H=\widetilde A_1-\widetilde A_0$, the actual resolvent identities on the full slab, then restriction to the diamond, imply
\[
 \norm{H(J-J_\ell)}_2+\norm{H^*(F-F_\ell)}_2\le C T^4\ell^2.
\]
In detail, the high-spatial-frequency remainder in either input carries $T^2$, the free estimate and bounded inverse give $O(T^2\ell^2)$ for the corresponding driven solution; the difference resolvent inserts one multiplication by $\widetilde W_1-\widetilde W_0=O(T^2)$ and one uniformly bounded propagator. The adjoint uses advanced propagators. Thus
\[
 |\langle F_\ell,HJ_\ell\rangle-\langle F,HJ\rangle|
 \le C T^4\ell^2.
\]
Choose $\ell$ comparable to a sufficiently small constant times $\min(1,\sqrt{g/T})$. Then the error is at most $k_1gT^3/4$; in particular it is at most one quarter of the certified signal for every difference at least $g$.

The known terms of $J,F$ are $Pu,Pv$ plus the two geometry-only curvature profiles (multiplied by unknown scalar coefficients). Include all four such profiles and the two product spaces $p\otimes E_\ell$ in a common subspace $S$. Its dimension is at most $4+2\dim E_\ell$, giving the claimed order. It contains the two approximate witnesses exactly. If some are linearly dependent, use only the independent span. Though piecewise-affine functions need not be smooth, $C_c^\infty$ is dense on the diamond: take an orthonormal basis in $S$, approximate each element by a smooth compact function and orthonormalize the approximations. In finite dimension the resulting isometry $V:S\to L^2(D_1)$ can be made arbitrarily close to the inclusion in operator norm. For unit inputs $x,y\in S$ each compressed bilinear pairing changes by at most $2\norm H\norm{V-I}$; the full-slab bound gives $\norm H\le C T^2$ uniformly. Choose $\norm{V-I}$ sufficiently small compared to $gT$. This yields the same bound with, for example, half the retained signal, without any increase in dimension. Apply the inverse coordinate scaling to obtain a smooth subspace in the actual diamond; the response norms multiply by $T^2$. Dividing the witness by its bounded norm product proves the compression lower bound.

Choose an orthonormal real basis of the subspace. Its pairwise source--test responses specify a real $D\times D$ matrix. Entrywise absolute error at most $\eta$ causes operator norm error at most $D\eta$, by the Frobenius bound. If two coupling values differing by at least $g$ were consistent with the same observations, their compressed matrices would differ by at most $2D\eta$, contradicting the lower bound for sufficiently small $k_3$. For the second menu take a $1/4$-net of the real unit sphere, with at most $9^D$ elements (disjoint radius-$1/8$ balls in the radius-$9/8$ ball). Query every ordered pair. For any real matrix $B_*$ its maximum absolute pairing on the net is at least $\norm{B_*}/2$, by approximating unit maximizing source and test and the triangle inequality. Thus an absolute error of at most $k_4gT^5$ separates the same nuisance classes. The feasible coupling set for either menu, when nonempty, has diameter less than $g$. This decision/estimation statement only asserts existence and known preassigned queries, not an efficient computation of that set.
\end{proof}
At fixed small $T$ these bounds distinguish precision from menu size. The polynomial basis scheme has $O(g^{-3})$ pairings with sufficient per-query error proportional to $g^{5/2}$ (a sufficient threshold can be chosen proportional to $gT^5/D$). The net scheme permits linear precision with much larger menu. Conversely the constant-shift pair permits identical reported values for all possible scalar queries when absolute error reaches $C gT^5$, even if adaptive. This does not impose a polynomial lower bound on query number or show that a fixed menu suffices. The proof of this particular finite-menu theorem uses overlapping supports; the next section supplies a different witness for delayed response. No unknown-potential-dependent query is actually required by the finite constructions.

\section{A single predetermined source with strictly delayed readout}
\label{sec:delayed}
The preceding rich-access theorem used overlapping source and detector
supports. This is not essential to the sharp precision law. We show
that a single known early source suffices, provided the late local
field can be read with enough independently chosen scalar tests.
The observation is still a calibrated linear response, not a
particular detector implementation. Unlike general inverse-potential
recovery with a single source \cite{WaveSingle}, we seek only the
curvature coefficient in the presence of the entire bounded static
nuisance class, with a quantitative shrinking-window resource.

\begin{theorem}[Sharp delayed one-source separation]
\label{th:delay}
Under the hypotheses of Theorem~\ref{th:operator}, there are a
fixed unit-normalized real smooth source profile $J$ on the
dimensionless diamond, supported in $1/4<s<1/3$, and a fixed
open interior late cylinder $B$ with time support in
$0.39<s<0.43$, such that, for all $T\le T_*$,
\[
 \left\|1_{B_T}(G_1-G_0)J_T\right\|_2
       \ge k |c_1-c_0|T^5.
\]
Here $J_T(t,x)=T^{-2}J((t-t_0)/T,(x-x_0)/T)$ and $B_T$ is
the scaled cylinder. Only tests in $B_T$ are needed, hence
there is a strict temporal gap between driving and detection.
The legal constant-shift pair in Theorem~\ref{th:operator}
gives the matching upper bound even for arbitrary delayed
sources and tests. Constants are independent of both static
potentials and the coupling difference.
\end{theorem}

\begin{proof}
Use unitary scaling to the unit diamond, as in the proof of
Theorem~\ref{th:menu}. Write $a_s=a(t_0+Ts)$ and
$R_s=R(t_0+Ts)$ (a prime on these functions below means a
derivative in $s$). Set $V_i=T^2 a_s^2(U_i(x_0+Ty)+c_iR_s)$,
$\mathcal L_i=\partial_s^2-\Delta_y+V_i$, and $w_i$ the
zero-past solution of $\mathcal L_i w_i=J$ on the full slab.
Let $z=w_1-w_0$. All $V_i$ and their first time derivatives
are bounded by $CT^2$ without any bound on spatial derivatives.
The same holds for $V_1-V_0$.

Here are concrete supports. Choose a nonzero nonnegative
smooth time pulse supported in $(0.28,0.30)$, and a nonnegative
smooth spatial cutoff equal to one on the ball of radius $0.20$
and supported in the ball of radius $0.24$, both centered at
the origin. Their product normalized in $L^2$ is $J$. It is
strictly inside the causal diamond. Take
$B=(0.39,0.43)\times(-0.04,0.04)^3$. Pick fixed
nonnegative nonzero $h\in C_c^\infty((0.40,0.42))$ and
$\varphi\in C_c^\infty((-0.03,0.03)^3)$.
For $(s,y)$ on the support of $h\varphi$, each backward
free-wave sphere from $(s,y)$ to the source time $\tau$
has points with norm at most
$0.03\sqrt3+(0.42-0.28)<0.20$. Thus the three-dimensional
Kirchhoff formula for the free solution $w_*$ of $Pw_*=J$
gives a uniform strictly positive value there: it equals
the positive integral of the normalized time profile
against $s-\tau$. The retarded resolvent and uniform
slab bound show $\|w_i-w_*\|_2\le CT^2$. Consequently
$\int h\varphi w_0^2\ge b_0>0$ for sufficiently small
$T$, uniformly in the nuisance, by weighted $L^2$ continuity.
Only this integral lower bound is required; no pointwise
perturbation estimate for the rough spatial potential is used.

On the late cylinder $\mathcal L_1 z=-(V_1-V_0)w_0$.
Use the particular real compact function
\[
 v=a_s^{-2}\varphi(y)\left(h'(s)w_0(s,y)
                         +2h(s)\partial_s w_0(s,y)\right).
\]
It is supported strictly inside $B$, and satisfies the exact
identity $a_s^2 v w_0=\varphi\partial_s(h w_0^2)$.
Integration by parts in time annihilates the static
potential difference at each spatial point. Hence
\begin{align*}
 \langle\mathcal L_1 v,z\rangle
 &=-\langle v,(V_1-V_0)w_0\rangle\\
 &=T^2(c_1-c_0)\int R_s' h\varphi w_0^2.
\end{align*}
Since $R_s'=T R'(t_0+Ts)$ has a fixed sign and magnitude
at least $k_0T$ for small $T$, the absolute value is bounded
below by $k_0 b_0|c_1-c_0|T^3$.

We verify that $\mathcal L_1v$ is uniformly bounded in
$L^2$ with no uncontrolled spatial derivative of $U_i$.
The free wave energy estimate on the unit slab with zero
initial data, followed by Gronwall for the bounded
multiplication potential, bounds the $L^2$ norms of $w_0$,
$\partial_s w_0$, and $\nabla w_0$ by a constant depending on $J$.
The time derivative solves
\[
 \mathcal L_0 \partial_s w_0=\partial_s J-(\partial_s V_0)w_0
\]
with zero past data. The same energy estimate bounds
$\partial_s^2 w_0$ and $\nabla\partial_s w_0$ uniformly.
On $B$, $J=\partial_sJ=0$, so
$\mathcal L_1w_0=(V_1-V_0)w_0$ and
$\mathcal L_1\partial_s w_0=(V_1-V_0)\partial_s w_0-
(\partial_s V_0)w_0$.
Leibniz expansion of $\mathcal L_1 v$ uses only these
quantities, first derivatives of $w_0,\partial_s w_0$ and
fixed smooth multipliers with bounded derivatives. This proves
$\|\mathcal L_1 v\|_2\le C$. Smoothness follows from the
assumed smooth potentials; the estimates involve no spatial
derivative bound. Therefore Cauchy--Schwarz gives
$\|1_Bz\|_2\ge k|c_1-c_0|T^3$. Returning to the original
unitary coordinates multiplies this response norm by $T^2$,
proving the result. The earlier constant-shift adversary is an
upper bound for the whole response operator, hence also for
the restricted source and late test. No advanced propagation
or dependence of the prescribed source on the unknown model
is used. The test $\mathcal L_1v$ is a proof witness, not a
preassigned single scalar test.
\end{proof}

\begin{theorem}[Polynomial one-source delayed scalar access]
\label{th:delaymenu}
Fix $0<g\le2C_0$ and $0<T\le T_*$. For the same one
early source there is a known, predetermined family of $D$
smooth unit-norm late tests, with
\[
 D\le C(1+1/(gT))^2,
\]
that separates all pairs with $|c_1-c_0|\ge g$ under
absolute scalar errors at most $k_1 gT^5/\sqrt D$.
Using a $1/4$-net of the test sphere instead, at most $9^D$
tests suffice at the sharp rich-access precision $k_2 gT^5$.
All tests are strictly delayed and no second source is
required. This is an upper bound on query count, not a matching
cardinality converse or a claim of one scalar measurement.
\end{theorem}
\begin{proof}
In the same scaled coordinates, the solution difference
has uniformly bounded $H^2$ norm of order $T^2$ on the
full slab. For clarity, set $F=-(V_1-V_0)w_0$.
The previous energy and coefficient bounds imply
$\|F\|_2+\|F_s\|_2\le CT^2$. The zero-past
equation $\mathcal L_1 z=F$ gives
$\|z\|_2+\|z_s\|_2+\|\nabla z\|_2\le CT^2$.
Differentiating in time gives
$\mathcal L_1 z_s=F_s-(V_1)_s z$, with the right
side again $O(T^2)$ in $L^2$ and zero past data. Thus
$\|z_{ss}\|_2+\|\nabla z_s\|_2\le CT^2$.
Finally $\Delta_y z=z_{ss}+V_1z-F$ is $O(T^2)$
in $L^2$, and by spatial Plancherel the same holds
for all second spatial derivatives. This proves the
assertion without a spatial derivative of the potential.

Subdivide the fixed four-dimensional rectangular cylinder $B$
into comparable boxes of side $\ell$ and project
orthogonally onto the discontinuous piecewise affine functions.
The dimension is $O(\ell^{-4})$. On each box subtract
an affine function with matching mean and average gradient;
two Poincar\'e inequalities bound the $L^2$ residual by
$C\ell^2$ times the $L^2$ Hessian. Summing gives projection
error at most $C\ell^2 T^2$ for $1_Bz$. Choose
$\ell$ comparable to a sufficiently small constant times
$\min(1,\sqrt{gT})$. It follows from Theorem~\ref{th:delay}
that the projected norm is at least $k|c_1-c_0|T^3/2$.
Smooth compact functions in the open cylinder approximate
the finitely many basis vectors arbitrarily closely in $L^2$;
orthonormalize so the corresponding finite-dimensional
isometry differs from inclusion by $o(gT)$ in norm.
The $O(T^2)$ bound on $z$ ensures that the smoothed
projection still retains the desired gap. Scale back to
the physical coordinates, including the factor $T^2$ in
the response. The vector of these $D$ scalar differences
has Euclidean norm at least $k' gT^5$.
An absolute error cap $\eta$ per entry can hide a vector of
norm at most $2\sqrt D\eta$. Alternatively take a $1/4$-net
of this real unit sphere (size at most $9^D$); some scalar
difference is at least three quarters of its norm, proving
the linear precision assertion. None of the actual queries
depends on the unknown pair of potentials.
\end{proof}

\section{Why a potential-scale prior is necessary}
Even for positive constant static \(U=m_*^2\), on any fixed compact slab \(I\) of the known smooth geometry with bounded \(c\), the full active response can be screened as \(m_*\to\infty\). For a spatial Fourier mode let \(Q_k(t)=|k|^2+m_*^2 a(t)^2+cq(t)\), where \(q(t)=a(t)^2R(t)\). For sufficiently large \(m_*\), \(Q_k\ge |k|^2+C m_*^2>0\) and \(|Q_k'|\le C'Q_k\) uniformly in \(k,m_*\). For the forced solution with zero past data, define \(E=|\dot\psi_k|^2+Q_k|\psi_k|^2\). Direct differentiation gives
\[
 E'\le 2\sqrt E\,|J_k|+C'E.
\]
Gronwall for the regularized square root implies
\(\sqrt{E(t)}\le C_I\int_{\inf I}^{t}|J_k(\tau)|\,d\tau\).
Since \(Q_k\) controls \(m_*^2|\psi_k|^2\), Young and spatial Plancherel give \(\norm{G_{c,m_*^2}}\le C_I/m_*\) on \(L^2(I\times\mathbb R^3)\). The exact resolvent identity at the \emph{same} positive constant potential yields
\[
 \norm{G_{c,m_*^2}-G_{c',m_*^2}}\le C_I|c-c'|/m_*^2.
\]
For any fixed positive absolute precision, choose \(m_*\) large enough that every unit-norm active query in the slab allows the same answer under two different couplings. This is a uniform finite-precision obstruction even for the whole response operator, not just one unlucky finite menu. It does not exclude noiseless inversion or pointwise adaptive recovery when precision can approach zero without a fixed resource cap.

\section{Limits of fixed scalar compression of the delayed response}
\label{sec:scalarlimits}
Theorem~\ref{th:delay} is an injectivity and precision result for the
\emph{entire} late response, while Theorem~\ref{th:delaymenu} permits a
menu depending on the target gap $g$. We now ask whether a fixed finite
menu, with exact noiseless values, determines $c$ on the whole prior.
Keep the same source $J$, cylinder $B$, and sufficiently small $T>0$
of Section~\ref{sec:delayed} fixed, including the strict temporal
separation. Assume $M,C_0>0$; the interior of the prior is
$|c|<C_0$, $\norm U_\infty<M$. A constant potential with value in
$(-M,M)$ is allowed. No spatial derivative bound is added.

In the scaled coordinates of Section~\ref{sec:delayed}, denote
$Q(y)=U(x_0+Ty)$, $a_s=a(t_0+Ts)$, $R_s=R(t_0+Ts)$, and
\[
 L=\partial_s^2-\Delta_y+W,\qquad
 W=T^2 a_s^2(Q+cR_s),\qquad w=GJ,\quad G=L_{\rm ret}^{-1}.
\]
Here and below the retarded inverse is on the full unit-time slab,
with zero past data, not a boundary condition on $B$. Let
$f_1,\ldots,f_n\in C_c^\infty(B;\mathbb R)$ be fixed, each of unit flat
$L^2$ norm. The actual physical-conformal responses are
\begin{equation}\label{eq:scalar-menu-map}
 F_i(c,Q)=T^2\langle f_i,w\rangle_B .
\end{equation}
Indeed the unitary dilation $S_T\psi(s,y)=T^2\psi(t_0+Ts,x_0+Ty)$
conjugates the conformal wave operator to $T^{-2}L$ and the retarded
inverse to $T^2G$. Both source and test are pulled back by $S_T^{-1}$;
the covariant functions are $J_g=a^{-3}J_T$ and $f_g=a^{-3}f_{i,T}$ as
in Section~1. Equality of $F$ is equality of the actual measured
scalars with the same normalization. Call two legal parameters with
different $c$ and equal $F$ an \emph{exact alias}.

\subsection{Every single fixed scalar has an exact alias}
\begin{theorem}[No exact reconstruction from one delayed scalar]
\label{th:onealias}
Every fixed real unit smooth compact test in $B$ admits an exact alias
at two distinct interior couplings, already with two constant static
potentials in $(-M,M)$. Consequently a menu consisting of multiples
of one test cannot identify the coupling on the prior.
\end{theorem}
\begin{proof}
For the fixed test, restrict \eqref{eq:scalar-menu-map} to $Q(y)=q$ and
write the scalar as $S(c,q)$. This map is real analytic locally in
$(c,q)$ for every finite real $q$, even outside the physical prior.
To see this, the free retarded propagator has a time-convolution
majorant $r$ on $0<r<1$. For any bounded multiplication $W$, iteration
gives
\[
 \norm{(G_{\rm free}W)^j}\le
 \frac{\norm W_\infty^j}{(2j)!}.
\]
The Volterra inverse of $I+G_{\rm free}W$ therefore exists for every
finite $q$, including negative $q$. Locally about any such background
the multiplication resolvent series for $(I+G\,\delta W)^{-1}$ gives
analyticity in bounded parameter increments.

If $\partial_q S(c_*,q_*)\ne0$ at some point of the open prior, the
analytic implicit-function theorem gives $q(d)$, $q(0)=q_*$, such that
$S(c_*+d,q(d))=S(c_*,q_*)$ for all sufficiently small $d$.
The strict prior margins and continuity make both parameters legal
for small nonzero $d$.

Otherwise, for each interior $c$ the function of $q$ is constant on
$(-M,M)$ and hence on the entire real axis by real analyticity.
The large positive constant-potential screening of Section~8 forces
this constant to vanish. In detail, in these scaled coordinates the
Fourier-mode frequency squared is
$\Omega_k=|k|^2+T^2 a_s^2(q+cR_s)$.
For $q\ge\max(1,2C_0\norm{R_s}_\infty)$,
$\Omega_k\ge |k|^2+T^2(\min a_s)^2 q/2$ and
\[
 \frac{|\partial_s\Omega_k|}{\Omega_k}
 \le \norm{\partial_s(a_s^2)/a_s^2}_\infty
       +2C_0\norm{\partial_s R_s}_\infty/q .
\]
Thus the energy estimate of Section~8, with $T$ fixed, applies
uniformly in $k,q,c$; in particular
$\norm{w(c,q)}_2\le C_Tq^{-1/2}\norm J_2$. It follows that
$S(c,q)\to0$ as $q\to+\infty$. So $S(c,0)=0$ for every interior
$c$, giving an alias with $q=0$ at both couplings. The continuation
outside the prior proves an identity inside it; it does not use an
out-of-prior physical adversary.
\end{proof}
This is an existence statement for each test, not a uniform lower
bound on the aliased coupling gap, nor a claim that an alias occurs
near any specified background.

\subsection{Exact nonlinear aliases from full static sensitivity rank}
For an arbitrary menu, use a real static direction
$b\in C_c^\infty(\mathbb R^3)$ and coupling direction $\gamma$.
For small bounded increments the new solution is
$(I+G H)^{-1}w$ with $H=T^2a_s^2(b+\gamma R_s)$. The resolvent series
gives the true Fr\'echet derivative (in the bounded multiplier norm)
and a quadratic remainder:
\begin{equation}\label{eq:scalar-tangent}
 \delta w=-T^2G\big(a_s^2(b+\gamma R_s)w\big),
 \qquad L\delta w=-T^2a_s^2(b+\gamma R_s)w .
\end{equation}
In particular, every finite slice of smooth static directions is
analytic. With $p_i=G^*f_i$ (zero extension of the test to the slab),
the exact sensitivity of \eqref{eq:scalar-menu-map} is
\begin{align}
 D_Q F_i[b]&=-T^4\int b(y)K_i(y)\,dy,\\
 K_i(y)&=\int_0^1 a_s^2w(s,y)p_i(s,y)\,ds,\\
 D_cF_i&=-T^4\iint a_s^2R_s w p_i\,ds\,dy .
 \label{eq:scalar-adjoint}
\end{align}
The kernels are integrable by Cauchy--Schwarz. The advanced adjoint
here is only a calculation, not advanced signalling. Full nuisance
rank $n$ means that no nonzero $\alpha\in\mathbb R^n$ gives
$\sum_i\alpha_iK_i=0$ as a distribution. This equivalence follows
by taking the annihilator of the image of the compact static directions.

\begin{theorem}[Local exact alias under full nuisance rank]
\label{th:rankalias}
If $D_QF$ on smooth compact static directions has rank $n$ at some
interior $(c_*,Q_*)$, the fixed menu admits exact aliases at arbitrarily
small nonzero changes from $c_*$.
\end{theorem}
\begin{proof}
Choose real smooth compact $b_1,\dots,b_n$ with
$A_{ij}=D_QF_i[b_j]$ invertible. Apply the finite-dimensional analytic
implicit-function theorem to
\[
 F(c_*+d,Q_*+\textstyle\sum_j z_j b_j)-F(c_*,Q_*).
\]
It vanishes at $(d,z)=(0,0)$ with $z$-Jacobian $A$. The resulting
analytic $z(d)$ with $z(0)=0$ keeps all data exactly constant.
Since $\sum_j|z_j(d)|\norm{b_j}_\infty\to0$, the strict static bound
and coupling margins are preserved for small $d$. These perturbations
are genuine static spatial potentials after inverse dilation, not
time-dependent forcing coefficients.
\end{proof}
Linearly dependent tests may be removed first: their data are fixed
linear combinations at every parameter, not just at one tangent.

\begin{theorem}[Generic fixed finite scalar menus fail exact identification]
\label{th:generic-alias}
For each finite $n\ge1$, at any chosen interior background the tuples
of real unit smooth compact tests in $B$ with full static sensitivity
rank are relatively open and dense (both for the relative $L^2$
topology and the smooth test-function topology). In particular, fixing
one interior background, an open dense set of menus of each size $n$
admits exact aliases.
\end{theorem}
\begin{proof}
The positivity argument of Theorem~\ref{th:delay} supplies
$\int h\varphi w^2\ge b_0>0$ for the same fixed source and profiles:
the free backward spheres satisfy
$0.03\sqrt3+0.42-0.28<0.20$, and the $L^2$ perturbation of the
free field is $O(T^2)$. Smoothness and this integral imply a
nonempty open product $I_0\times O_0\Subset B$ where $w$ is nonzero,
at the selected background. Uniform pointwise nonvanishing over the
entire nuisance class is not needed.

Choose nonzero real smooth $b_j$ supported in $n$ mutually disjoint
spatial balls inside $O_0$. The actual directional late responses are
$v_j=-T^2G(a_s^2 b_j w)|_B$. They are linearly independent in
$L^2(B)$: a zero linear combination, acted on by $L$ distributionally
on $B$, gives $a_s^2w\sum_j\lambda_j b_j=0$ on $I_0\times O_0$.
Nonvanishing and disjoint spatial supports force every
$\lambda_j=0$. The wave responses themselves need not be disjoint.

Their Gram matrix is nonsingular; by $L^2$ density choose real
$g_i\in C_c^\infty(B)$ with $C_{ij}=\langle g_i,v_j\rangle$
nonsingular. For any original tuple $f_i$ perturb it to
$f_i+\epsilon g_i$. The determinant of
$[\langle f_i,v_j\rangle+\epsilon C_{ij}]$ is a polynomial in
$\epsilon$ with nonzero leading coefficient. Arbitrarily small
real $\epsilon$ avoid its roots. Separate unit normalization of each
test preserves nonsingularity, and the perturbed tuple converges to
the original in the smooth test-function topology (all supports lie
in one compact subset of $B$) and in $L^2$. Openness follows by keeping
the same directions at any full-rank tuple and using continuity of its
nonzero determinant. Multiplication by $T^2$ in the physical data
does not change rank. Theorem~\ref{th:rankalias} now supplies exact
aliases.
\end{proof}
This statement is topological, not a probability assertion. The
background can, for example, be fixed at $Q=0,c=0$ before choosing
the menu. The alias radius may depend on the menu, and no lower bound
on it is claimed.

\subsection{Exceptional test and conditional reduced rank}
The proof witness in Theorem~\ref{th:delay} shows why generic rank
is not universal at a design background. Fix a legal interior
reference with solution $w$ and operator $L$, and with the same
nonnegative compact $h,\varphi$ put
\[
 v=a_s^{-2}\varphi(h'w+2hw_s),\qquad f_{\rm raw}=Lv.
\]
These are real and compactly supported in $B$. At this reference,
\eqref{eq:scalar-tangent} and integration by parts give
\begin{align}
 T^2\langle f_{\rm raw},\delta w\rangle
 &=-T^4\iint\varphi (b+\gamma R_s)\partial_s(hw^2)\,ds\,dy\
 &=T^4\gamma\iint R_s' h\varphi w^2\,ds\,dy .
 \label{eq:exceptional-tangent}
\end{align}
Static sensitivity vanishes pointwise in space after time
integration, whereas the coupling derivative is nonzero since
$R_s'=TR'(t_0+Ts)$ has fixed nonzero sign and the weighted
integral is bounded below. Hence $f_{\rm raw}\ne0$; the uniform bound
on $Lv$ in the proof of Theorem~\ref{th:delay} shows that the unit
test $f_{\rm raw}/\norm{f_{\rm raw}}_2$ has curvature sensitivity
of magnitude at least $kT^5$. The test can be frozen at the chosen
design background. Nuisance annihilation is proved \emph{at} that
background, not exclusively there and not globally. In particular
it does not give exact scalar inversion; Theorem~\ref{th:onealias}
applies to this test too.

\begin{lemma}[Conditional reduced-rank alias]\label{lem:reducedrank}
Let $r$ be the maximal static derivative rank attained on the legal
interior for a fixed menu. At an attaining point choose $r$ compact
spatial directions and $r$ output rows with an invertible minor.
If, in a neighborhood on the corresponding $r$-direction slice,
the curvature derivative belongs to the span of those static
columns at every point, there is an exact local alias.
\end{lemma}
\begin{proof}
The minor remains nonsingular near the point. Solve the $r$ selected
data equations by the implicit-function theorem as the coupling
varies, preserving the strict prior margins. Along this curve the
derivative of the full data belongs to the span of the $r$ slice
columns by hypothesis, and its selected $r$ rows vanish. Projection
onto those rows is injective on that span, hence the full derivative
vanishes. Integrating yields equality of all data. For $r=0$ the
hypothesis simply makes the data constant along the local coupling
interval at the fixed reference potential.
\end{proof}

For persistent deficient rank $r<n$, the remaining $n-r$ outputs
need not obey fixed linear relations: the static column span can
vary with $(c,Q)$. The hypothesis of Lemma~\ref{lem:reducedrank}
must hold in a neighborhood; a single tangent relation is not
sufficient to make the nonlinear data constant. Nor does a common
large-$q$ vector limit imply an exact overlap of legal data.
For example, the abstract map $(x,cx)$ on $x>0$ has a common
zero limit but determines $c$; this is only a logical illustration,
not a wave model. Thus this argument alone does not establish failure of every fixed
finite menu. Section~\ref{sec:double-scalar} resolves the missing
physical rank inclusion for two tests on sufficiently short windows. The universal exclusion up through two scalars is established
here and in Section~\ref{sec:double-scalar}; Section~\ref{sec:all-finite}
extends it to every fixed finite menu on the same sufficiently short
window. A matching noisy query-count lower bound remains unresolved.
This is consistent with the positive, gap-dependent access theorem
and the full late-field separation.

The multiplication derivative and implicit-function principle are
standard inverse-problem tools: the forced derivative in
\cite{WaveDeriv} has the same structure. Single-source results such
as \cite{WaveSingle,StefanovUhlmann} use function-valued observations,
not a fixed number of real scalar pairings; finite-data stability
under structural prior restrictions is studied in \cite{AlbertiSantacesaria}.
Here the specific conclusions concern the fixed strictly delayed
FLRW source, the bounded unrestricted smooth static nuisance, and
the curvature target. No general inverse-hyperbolic classification
or priority claim is implied.

\section{Universal exact aliases for two fixed delayed scalars}
\label{sec:double-scalar}
The full-rank and conditional reduced-rank mechanisms of
Section~\ref{sec:scalarlimits} leave a question about exceptional
menus. For two readings the missing rank inclusion can be established
using arbitrarily high spatial-frequency \emph{static} variations
of the actual retarded wave equation. Here all asymptotic estimates
are at a fixed background and fixed derivative order, not in a
joint limit of time, order and frequency.

\subsection{Model and statement}
Keep the source and cylinder of Section~\ref{sec:delayed}: the
unit-normalized product source has a nonnegative nonzero smooth
temporal pulse supported in $(0.28,0.30)$ and a spatial cutoff equal
to one on the radius-$0.20$ ball and supported in the radius-$0.24$
ball. The late cylinder is $B=(0.39,0.43)\times(-0.04,0.04)^3$.
The unitary dilation $S_T$ of Section~\ref{sec:scalarlimits} gives
\[
 A(s)=T^2a(t_0+Ts)^2,\qquad R_s=R(t_0+Ts),\qquad
 Q(y)=U(x_0+Ty).
\]
On $\Omega=(0,1)\times\mathbb R^3$ write
\[
 P=\partial_s^2-\Delta_y,\quad L=P+W,\quad
 W=A(s)(Q(y)+cR_s),\quad G=L^{-1}_{\rm ret},\quad w=GJ.
\]
There is no boundary at $B$. Fix arbitrary real unit tests
$f_1,f_2\in C_c^\infty(B)$, extended by zero to $\Omega$, and set
$F_i=T^2\langle f_i,w\rangle$ as in \eqref{eq:scalar-menu-map}.
The legal open prior is
\[
 \mathcal P=\{(c,Q): |c|<C_0,\ Q\in C^\infty(\mathbb R^3;\mathbb R)
 \cap L^\infty,\ \norm Q_\infty<M\}.
\]
Here $C_0,M>0$ and no spatial derivative bound is imposed.

\begin{theorem}[Every pair of fixed delayed scalar tests has an exact alias]
\label{th:double-alias}
Under the hypotheses of Theorem~\ref{th:delay}, in particular
$a>0$ smooth and $R'(t_0)\ne0$, there is a sufficiently small
$T_*>0$, independent of the tests and the unknown parameters,
such that for each fixed $0<T<T_*$ and every pair above there
are $(c_1,Q_1),(c_2,Q_2)\in\mathcal P$ with $c_1\ne c_2$ and
\[
 F(c_1,Q_1)=F(c_2,Q_2).
\]
If the maximal real static sensitivity rank is positive, aliases
exist at arbitrarily small nonzero coupling changes from any
interior point attaining that rank. If it is zero, both outputs
are constant in $c$ at each fixed legal $Q$. No menu-independent
positive lower bound on the attainable alias gap is asserted.
The new argument requires $R_s=r(A(s))$ for a continuous $r$
on the range of $A$; strict monotonicity on the sufficiently
short one-sided window guarantees this condition.
\end{theorem}

\subsection{Exact analytic retarded derivatives}
The free retarded inverse $G_0$ has time-convolution majorant
$r$ for $0\le r\le1$, by the spatial multiplier
$\sin(r|D|)/|D|$. The $j$-fold convolution of this majorant
is $r^{2j-1}/(2j-1)!$ for $j\ge1$. Young's inequality gives
\[
 \norm{(G_0W)^j}_{2\to2}\le\norm W_\infty^j/(2j)! .
\]
The normally convergent Volterra series thus gives the bounded
inverse $G=(I+G_0W)^{-1}G_0$, even for bounded complex $W$.
For smooth $v$ with zero initial position and velocity and
$Lv\in L^2$ in the support class used below, retarded
uniqueness gives $GLv=v$.

Finite propagation follows termwise from the free propagation
cone in the Volterra series, whose $L^2$ limit preserves support.
The real forward solution $w$ and advanced adjoint solutions
$p_i=G^*f_i$ have bounded spatial support on the slab, with $w$
zero before the source and $p_i$ zero after the test. They are
smooth up to the time endpoints. Indeed one may cut off $Q$
outside a compact spatial region containing their causal supports
and apply differentiated wave energy estimates at arbitrary
finite order to smooth data and sources. Uniqueness and finite
speed identify these solutions with the original ones. Only
derivative bounds on a compact set at a fixed background are
used. The advanced inverse enters solely by adjointness.

Let $M_b$ be multiplication by $A(s)b(y)$. For sufficiently
small bounded increments,
\[
 w(c+d,Q+b)=(I+G(M_b+d A R_s))^{-1}w(c,Q),
\]
where the time-dependent term denotes multiplication. The
norm-convergent Neumann series proves real analyticity in each
finite real slice and yields the exact derivatives
\begin{equation}\label{eq:double-first}
 D_QF_i[b]=-T^2\int_\Omega p_i A b w,\qquad
 D_cF_i=-T^2\int_\Omega p_i A R_s w .
\end{equation}
These equal the factors $-T^4$ in \eqref{eq:scalar-adjoint}
when $a_s^2$ replaces $A$. Selecting the coefficient of the
product of $m$ distinct direction parameters in the series
gives, for $m\ge1$,
\begin{equation}\label{eq:double-mixed}
 D_Q^m F_i[b_1,\ldots,b_m]=(-1)^m T^2\!
 \sum_{\pi\in S_m}\int_\Omega
 p_i M_{b_{\pi(m)}}G M_{b_{\pi(m-1)}}G\cdots G M_{b_{\pi(1)}} w .
\end{equation}
For $m=1$ the chain has no inner inverse. The outer inverse
has already been transferred to $p_i$ by adjointness. Complex
directions below denote the complex \emph{bilinear} extension
of the real pairings and multilinear derivatives, not a
conjugated oscillatory direction. Only real potentials are
used for actual data. The following bound is uniform over
direction amplitudes at the fixed background:
\begin{equation}\label{eq:double-bound}
 |D_Q^m F_i[b_1,\ldots,b_m]|
 \le T^2m!\norm{p_i}_2\norm w_2\norm G^{m-1}
 \norm A_\infty^m\prod_{j=1}^m\norm{b_j}_\infty .
\end{equation}
Every finite real list of smooth compact directions is legal
with sufficiently small real coefficients by strict margins.

\subsection{High-frequency static variations of the true inverse}
Fix a real unit spatial vector $e$, a fixed nonzero real $\sigma$,
and a smooth amplitude $h(s,y)$ with common compact spatial
support and vanishing near $s=0$. For $k\ge1$ direct differentiation
gives
\[
 L(e^{ik\sigma e\cdot y}v)=e^{ik\sigma e\cdot y}
 (k^2\sigma^2v-2ik\sigma\partial_e v+Lv).
\]
For an integer $K\ge3$ take
\begin{align*}
 v^{(K)}&=e^{ik\sigma e\cdot y}\sum_{j=2}^K k^{-j}v_j,
 \qquad v_1=0,\quad v_2=\sigma^{-2}h,\\
 v_{j+2}&=\sigma^{-2}(2i\sigma\partial_e v_{j+1}-Lv_j)
 \quad(1\le j\le K-2).
\end{align*}
All coefficients are smooth, spatially compact and zero near
the initial end. Substitution cancels the powers through
$k^{2-K}$ and leaves exactly
\begin{align*}
 Lv^{(K)}-e^{ik\sigma e\cdot y}h
 =e^{ik\sigma e\cdot y}\big[&
 k^{1-K}(-2i\sigma\partial_e v_K+Lv_{K-1})\\
 &+k^{-K}Lv_K\big].
\end{align*}
The trial function has exactly the retarded zero initial
data. Hence the full-slab error satisfies
\begin{align}\label{eq:double-residual}
 \norm{G(e^{ik\sigma e\cdot y}h)-v^{(K)}}_2
 \le\norm G\big(&k^{1-K}\norm{-2i\sigma\partial_e v_K+Lv_{K-1}}_2\notag\\
 &+k^{-K}\norm{Lv_K}_2\big).
\end{align}
The coefficient norms are finite and independent of $k$.
No terminal or cylinder boundary condition is imposed, and no
homogeneous wave from incorrect initial data is omitted.
In particular $G(e^{ik\sigma e\cdot y}h)
=e^{ik\sigma e\cdot y}k^{-2}\sigma^{-2}h+O_{L^2}(k^{-3})$.
By increasing $K$ one obtains an expansion to any prescribed
absolute algebraic accuracy. This is a smooth-amplitude statement,
not an elliptic operator-norm approximation on arbitrary inputs.

For real smooth compact profiles $\chi_j$ and fixed integers
$\eta_j$, let $b_j^{(k)}=\chi_j(y)e^{ik\eta_j e\cdot y}$.
For one ordering in \eqref{eq:double-mixed} set
$S_\ell=\sum_{q=1}^\ell\eta_{\pi(q)}$. If all $S_\ell\ne0$
for $1\le\ell<m$, the leading chain before pairing with $p_i$ is
\begin{equation}\label{eq:double-chain}
 k^{-2(m-1)}e^{ikS_m e\cdot y}
 \left(\prod_{\ell=1}^{m-1}S_\ell^{-2}\right)
 A(s)^m w(s,y)\prod_{j=1}^m\chi_j(y).
\end{equation}
To justify composition to a prescribed absolute accuracy
$O(k^{-N})$, retain a finite inverse-power series through exponent
$N-1$, with $N>2(m-1)$. Apply \eqref{eq:double-residual} first to
$A\chi_{\pi(1)}w$. Each later multiplication shifts the phase
by the next frequency and multiplies the smooth coefficients by
$A\chi_j$; their support and initial vanishing persist. At
each inverse use \eqref{eq:double-residual} separately for each
retained smooth coefficient at the nonzero partial frequency,
with sufficiently large $K$. Terms with exponent at least $N$
are discarded. Any previously accumulated $L^2$ error passes
through bounded $G$ and bounded multipliers, never through a
high-frequency estimate for uncontrolled data. Thus the error
stays $O(k^{-N})$ through this finite chain, with leading
coefficient as in \eqref{eq:double-chain}. In particular its
leading-term error is $O_{L^2}(k^{-2(m-1)-1})$. For fixed order
the set of orderings and sublists is finite, and the maximum
of their constants gives uniformity in $k$ for all these chains.
No uniformity over backgrounds, profiles or all orders is implied.

If the final sum $S_m$ is nonzero, every retained coefficient
paired with $p_i$ is superalgebraically small by repeated spatial
integration by parts along $e$: the differentiated products are
integrable by smoothness and compact support. The absolute
remainder can be made arbitrarily small algebraically.
Consequently, for a list in which every nonempty subset sum
is nonzero, for every fixed $N$,
\begin{equation}\label{eq:double-nonres}
 D_Q^mF_i[b_1^{(k)},\ldots,b_m^{(k)}]=O(k^{-N}).
\end{equation}
For $m=1$ this holds directly by integration by parts.

Take now an arbitrary fixed derivative order $n\ge2$ (not a
number of readouts) and the resonant tuple
\[
 (\eta_1,\ldots,\eta_n)=(1,\ldots,1,-(n-1)).
\]
Every nonempty proper subset without the negative term has
positive sum; one containing it has negative sum, since at
most $n-2$ positive terms are present. The full sum is zero.
Thus all proper prefixes in every full ordering are nonzero;
every nonempty proper sublist satisfies \eqref{eq:double-nonres}.
The final oscillation cancels exactly in the full chain.
Using \eqref{eq:double-chain} in \eqref{eq:double-mixed} gives
\begin{equation}\label{eq:double-resonance}
\begin{aligned}
 k^{2(n-1)}D_Q^nF_i[b_1^{(k)},\ldots,b_n^{(k)}]
 &=(-1)^nT^2 C_n\int_\Omega A^nwp_i\prod_j\chi_j
   +O(k^{-1}),\\
 C_n&=\sum_{\pi\in S_n}\prod_{\ell=1}^{n-1}
 \left|\sum_{q=1}^\ell\eta_{\pi(q)}\right|^{-2}>0 .
\end{aligned}
\end{equation}
When the negative term is in position $r$ (one-based), the
proper prefix absolute values before it are $1,\ldots,r-1$;
after it they are $n-r,\ldots,1$. There are $(n-1)!$ labeled
permutations per position. By the binomial convolution,
\begin{equation}\label{eq:double-Cn}
 C_n=(n-1)!\sum_{r=1}^n\frac{1}{((r-1)!)^2((n-r)!)^2}
     =\frac{\binom{2n-2}{n-1}}{(n-1)!}.
\end{equation}
The coefficient never vanishes; all terms have the same sign
after extracting $(-1)^n$. No joint $n,k$ limit occurs.

\subsection{Persistent rank deficiency forces every time moment}
Assume first the maximal real static rank on $\mathcal P$ is one.
At any regular rank-one point choose a real compact smooth
anchor $b_*$ such that $u_i=D_QF_i[b_*]$, $u_1\ne0$, after
exchanging the two labels if needed. Since the rank is at most
one on the open legal prior, for every real compact $b$ the
minor identity holds throughout any nearby finite real static
slice at fixed $c$:
\begin{equation}\label{eq:double-minor}
 D_QF_1[b_*]D_QF_2[b]-D_QF_2[b_*]D_QF_1[b]=0.
\end{equation}
Let $\lambda=u_2/u_1$ and $p=p_2-\lambda p_1$ at the
base point. By \eqref{eq:double-first}, already
$\int_\Omega A wp\,\phi(y)=0$ for each real compact smooth $\phi$.

Differentiate \eqref{eq:double-minor} $n-1$ times in real
directions $b_1,\ldots,b_{n-1}$ and put $b=b_n$. The differentiated
identity is real multilinear in all $n$ entries and therefore
can be polarized to the complexified directions (expand into
their real and imaginary parts). The rank hypothesis is never
extended to complex backgrounds. With $I=\{1,\ldots,n-1\}$,
the product rule gives
\begin{equation}\label{eq:double-minor-derived}
\begin{split}
0=\sum_{S\subset I}\big(&D_Q^{|S|+1}F_1[b_*,(b_j)_{j\in S}]
 D_Q^{n-|S|}F_2[b_n,(b_j)_{j\in I\setminus S}]\\
-&D_Q^{|S|+1}F_2[b_*,(b_j)_{j\in S}]
 D_Q^{n-|S|}F_1[b_n,(b_j)_{j\in I\setminus S}]\big).
\end{split}
\end{equation}
Insert the oscillatory resonant tuple above. For every
$S\ne\varnothing$, the second factor in each product takes a
nonempty proper sublist and is $O(k^{-N})$ for every fixed $N$
by \eqref{eq:double-nonres}. The anchor-containing first factor
is $O(1)$ by \eqref{eq:double-bound}; it need not be oscillatory
or have nonzero partial sums. The $S=\varnothing$ term is
$u_1D_Q^nF_2-u_2D_Q^nF_1$. Dividing by $u_1$ shows
\[
 D_Q^n F_2[b_1^{(k)},\ldots,b_n^{(k)}]
 -\lambda D_Q^n F_1[b_1^{(k)},\ldots,b_n^{(k)}]=O(k^{-N})
\]
for every fixed $N$. Multiply by $k^{2(n-1)}$ and invoke
\eqref{eq:double-resonance} with $N>2(n-1)$.
Since $C_n>0$, the result is the exact identity
$\int_\Omega A^nwp\prod_j\chi_j=0$. Taking $\chi_1=\phi$
arbitrary and every other $\chi_j$ equal to one on its support,
and using the first derivative for $n=1$, gives
\begin{equation}\label{eq:double-moments}
 \int_\Omega A(s)^n w(s,y)p(s,y)\phi(y)\,ds\,dy=0
 \quad(n=1,2,\ldots).
\end{equation}
The argument applies at every regular point of the persistent
rank-one prior, not merely a single reference point.

If maximal rank is zero, all real static first derivatives
vanish identically on every finite real slice in the prior.
Repeated differentiation shows every higher derivative vanishes.
Polarization and \eqref{eq:double-resonance}, followed by
the same compact profiles, give \eqref{eq:double-moments}
separately with $p=p_i$ for each output.

\subsection{Curvature-column inclusion and the geometry threshold}
Since $wp\in L^1(\Omega)$ by Cauchy--Schwarz, assume the continuous
factorization $R_s=r(A(s))$ from the theorem. By polynomial
approximation on the compact real range of $A$, there are real
polynomials $P_j$ with $P_j(A(s))\to R_s$ uniformly on $[0,1]$.
The product $A P_j(A)$ is a finite combination of positive
powers of $A$ only. Equation~\eqref{eq:double-moments} and
uniform convergence thus give $\int_\Omega A R_s wp\phi=0$.
Take $\phi$ equal to one on the bounded spatial support of $wp$
(or use bounded expanding cutoffs and dominated convergence).
By \eqref{eq:double-first} this proves at every regular rank-one
point
\begin{equation}\label{eq:double-inclusion}
 D_cF_2=\lambda D_cF_1 ,
\end{equation}
so the real curvature column belongs to the real static span.
In the rank-zero case $D_cF_i=0$ everywhere in the legal
interior. These statements do not claim inclusion at isolated
rank-deficient points in a prior with rank two elsewhere.

The original FLRW assumption suffices to choose the window.
In conformal time,
\[
 R'(t_0)=6\left(\frac{a'''}{a^3}
             -3\frac{a''a'}{a^4}\right)(t_0)\ne0 .
\]
If $a'(t_0)\ne0$, its sign persists on a short right interval.
If $a'(t_0)=0$ but $a''(t_0)\ne0$, then
$a'(t_0+h)=h a''(t_0)+o(h)$ as $h\downarrow0$. If both vanish,
the curvature assumption forces $a'''(t_0)\ne0$, and
$a'(t_0+h)=h^2 a'''(t_0)/2+o(h^2)$. In all cases $a'$ has a
fixed nonzero sign for small positive $h$. Positivity of $a$
makes $a^2$, hence $A$, strictly monotone on the corresponding
closed window, even if $A'$ vanishes at the left endpoint.
The continuous inverse of $A$ on its compact range provides
$r=R\circ(t_0+T A^{-1})$. Neither analyticity nor a positive
lower bound on $|A'|$ is necessary. Choose $T_*$ as the smaller
of this geometry-only threshold and the earlier sufficient
threshold in Section~\ref{sec:delayed}, before choosing the
tests. At a larger nonmonotone window without factorization,
the moment identities alone do not control the curvature
moment; no alias theorem is asserted there by this argument.

\subsection{Exact nonlinear aliases and legality}
\begin{proof}[Completion of the proof of Theorem~\ref{th:double-alias}]
Let $r\in\{0,1,2\}$ be the maximum rank of the real derivative
$D_QF:C_c^\infty(\mathbb R^3;\mathbb R)\to\mathbb R^2$ on the
open legal prior. The maximum is attained because the possible
ranks form a finite nonempty set.

If $r=2$, choose any attaining point $(c_*,Q_*)$ and compact
real directions $b_1,b_2$ whose two static columns are independent.
The analytic implicit-function theorem at $(d,z)=(0,0)$ solves
\[
 F(c_*+d,Q_*+z_1(d)b_1+z_2(d)b_2)=F(c_*,Q_*),
 \qquad z_j(0)=0 .
\]
The Jacobian in $z$ is invertible; this is
Theorem~\ref{th:rankalias}. For small nonzero $d$ strict
interior legality follows by continuity.

If $r=1$, choose any regular attaining point and anchor $b_*$
as above. On the two-real-coordinate slice
$(c,Q)=(c_*+d,Q_*+zb_*)$, the anchor derivative $D_QF_1[b_*]$
remains nonzero in a legal open neighborhood by analyticity,
so every point there has rank one. The implicit-function
theorem solves
$F_1(c_*+d,Q_*+z(d)b_*)=F_1(c_*,Q_*)$ with $z(0)=0$.
At every point on this curve, use the local ratio
$\lambda(d,z)=D_QF_2[b_*]/D_QF_1[b_*]$. The static line and
\eqref{eq:double-inclusion} give
\[
 \frac{d}{dd}F_2
 =D_cF_2+z'(d)D_QF_2[b_*]
 =\lambda(d,z(d))\{D_cF_1+z'(d)D_QF_1[b_*]\}=0 .
\]
Thus both data are exactly constant on a small interval in
$d$, not merely to first order at $d=0$. This verifies the
neighborhood hypothesis of Lemma~\ref{lem:reducedrank} for
the persistent two-readout rank-one case. Choose small nonzero
$d$ with $|d|<C_0-|c_*|$ and
$|z(d)|\norm{b_*}_\infty<M-\norm{Q_*}_\infty$.
Analogous bounds with the sum of the two increments apply
in rank two.

If $r=0$, both coupling derivatives vanish everywhere as
proved above. At each legal $Q$ the interior coupling interval
is connected, hence both data are constant in $c$. For example,
$Q=0$ and any two distinct interior couplings suffice.
Dependent tests are included in the rank alternatives.
\end{proof}

The entire construction keeps $J,f_1,f_2$ fixed. The anchor
directions and oscillatory variations are proof devices for
existence of legal adversarial nuisance parameters; the final
aliases use real smooth static potentials and no additional
observations. Pullback by $U(x)=Q((x-x_0)/T)$ preserves the
supremum bound and smoothness. The actual response factor $T^2$
and the fixed covariant conversion of source and tests preserve
exact equality. This is consistent with complete delayed field
separation: equality of two scalar compressions is not equality
of the full wave response. The absence of any spatial derivative
bound is essential to this proof as written. We do not infer
a uniform coupling gap, a noisy minimax bound or a finite-frequency
version from this two-readout proof. Section~\ref{sec:all-finite}
extends the exact alias obstruction to arbitrary fixed finite menus. The exact companion checks independently enumerate
the labeled prefix sums and their position contributions for
orders $2$ through $7$; the all-order identity
\eqref{eq:double-Cn}, residual \eqref{eq:double-residual},
chain control and differentiated minors are the analytic proofs,
not extrapolations from those checks.

\section{Universal exact aliases for every finite fixed delayed scalar menu}
\label{sec:all-finite}
We now remove the cardinality restriction in Theorem~\ref{th:double-alias}.
The actual calibrated response and the short-window geometry remain the
same. The result is not obtained by combining separate pairwise aliases;
we construct one pair matching the entire finite menu simultaneously.

Keep $A(s),R_s,Q,L,G,w$, the source, the late cylinder $B$ and the open
prior $\mathcal P$ of Section~\ref{sec:double-scalar}. Fix any finite number
$N\ge1$ of real, smooth compact unit late tests $f_i$ and write
$F(c,Q)=(F_i(c,Q))_{i=1}^N$, with $F_i=T^2\langle f_i,w\rangle$.
In particular the common factor $T^2$ is that of the actual unitary
dilation, not a newly normalized field proxy. Denote by
$H_b=D_QF[b]$ the static column for a compact smooth real direction $b$.
With $p_i=G^*f_i$, these columns use the actual first variations
\eqref{eq:double-first}. All direction norms below refer to bounded
multipliers; no bound on spatial derivatives is imposed in the
physical prior.

\begin{theorem}[All finite fixed scalar menus are nonidentifying]
\label{th:all-finite}
Under the hypotheses and at the same sufficiently small fixed one-sided
window of Theorem~\ref{th:double-alias}, for each finite $N$ and each
fixed menu of such tests there are $(c_1,Q_1),(c_2,Q_2)\in\mathcal P$
with $c_1\ne c_2$ satisfying
\[
 F(c_1,Q_1)=F(c_2,Q_2)\quad\text{in }\mathbb R^N.
\]
Let $r$ be the maximum, over the actual real interior $\mathcal P$, of
$\operatorname{rank}(D_QF)$ on real compact smooth directions.
At every point attaining $r$, $D_cF$ belongs to the static column
space. If $r>0$ there is a real analytic exact alias curve through such
a point, with $c$ as a local coordinate. If $r=0$, $F$ is constant
in $c$ at every fixed legal $Q$. The window bound does not depend on
$N$; no positive menu-independent bound on the attainable alias
gap is obtained.
\end{theorem}

\begin{proof}[Proof of the all-rank moment inclusion]
The exact derivative and retarded-chain estimates
\eqref{eq:double-mixed}--\eqref{eq:double-resonance} apply
componentwise to each $f_i$ with no change in the physical model.
For clarity, the full retarded inverse, not a cylinder boundary inverse,
is bounded on the unit slab by its Volterra series, the differentiated
state is evaluated by the exact finite-slice Neumann series, and
$p_i,w$ are smooth with bounded spatial support. Cutting off the
smooth background outside the common causal support is allowed by finite
propagation. For arbitrary finite derivative order $m$ and fixed
amplitudes the norm estimate \eqref{eq:double-bound} is uniform
in the added frequencies, since only multiplier sup norms occur.
The retarded error estimate \eqref{eq:double-residual} carries the
correct zero initial data; for each fixed finite chain of nonzero
partial frequencies it can be truncated to arbitrary absolute order,
using only bounded inverses and multipliers on the accumulated
remainders. For a nonzero final frequency the smooth coefficients
paired with $p_i$ decay faster than any inverse power under integration
by parts. At order one this follows directly from
\eqref{eq:double-first}. Thus a nonempty proper sublist of the
minimally resonant list
\[
 (\eta_1,\ldots,\eta_m)=(1,\ldots,1,-(m-1)),\qquad m\ge2,
\]
has superalgebraically small derivative column, by
\eqref{eq:double-nonres}. The full list has the resonant limit
\[
 k^{2(m-1)}D_Q^mF[b_1^{(k)},\ldots,b_m^{(k)}]
 \longrightarrow (-1)^mT^2C_m V_m\left(\prod_{j=1}^m\chi_j\right),
 \qquad
 V_m(\varphi)=\left(\int_\Omega A^m w p_i\varphi\right)_{i=1}^N,
\]
where $b_j^{(k)}=\chi_j(y)e^{ik\eta_j e\cdot y}$,
$C_m=\binom{2m-2}{m-1}/(m-1)!>0$ by \eqref{eq:double-Cn}.
These estimates concern fixed $m,N$ and real background, followed
by $k\to\infty$; multilinear complexification does not change the
actual real model. The proper sublists are disjoint sets of direction
\emph{labels}, not disjoint spatial supports (the latter would
annihilate the desired full local product).

Suppose $1\le r<N$, and fix any point of maximum rank. This
integer maximum is attained, since possible ranks form a nonempty
finite set of integers. Select fixed real compact smooth anchors
$a_1,\ldots,a_r$ whose columns $U_j=H_{a_j}$ at this point are
independent; in this section $a_j$ are spatial directions, not the
scale factor. Write $U=[U_1,\ldots,U_r]$, and choose the ordered
row set $I$ of size $r$ so that $U_I$ is invertible. For every
extra row $t\notin I$, let $P_{I,t}$ select these rows followed
by $t$. Throughout the real interior at fixed $c$ the minor
\begin{equation}\label{eq:all-minor}
 \det P_{I,t}[H_{a_1},\ldots,H_{a_r},H_b]=0
\end{equation}
holds for every real compact smooth $b$, by maximality of $r$.
The anchors and chosen row set are frozen; this is an identity
on every sufficiently small real static slice, not merely at
one rank-deficient point. The strict interior margins allow each
finite slice even when the frequencies of its directions are high.

For $m\ge2$ differentiate \eqref{eq:all-minor} in the distinct
labeled directions $b_1,\ldots,b_{m-1}$ with $b=b_m$ fixed. By
multilinearity of the determinant and the product rule,
\begin{equation}\label{eq:all-alloc}
 0=\sum_{\alpha:\{1,\ldots,m-1\}\to\{1,\ldots,r+1\}}
      \det P_{I,t}[C_1(\alpha),\ldots,C_{r+1}(\alpha)],
\end{equation}
where, writing $E_j=\alpha^{-1}(j)$,
\[
 C_j(\alpha)=D_Q^{1+|E_j|}F[a_j,(b_\ell)_{\ell\in E_j}]
 \quad (j\le r),\qquad
 C_{r+1}(\alpha)=D_Q^{1+|E_{r+1}|}F[b_m,(b_\ell)_{\ell\in E_{r+1}}].
\]
The labeled derivative allocations include all empty parts,
multiple strikes on one anchor and arbitrary divisions among
anchors. Every allocation appears once; this derivation does
not differentiate a moving inverse minor or annihilator.
The identity first holds for real directions, then for the
complexified multilinear expression at the same real background.

Insert the minimally resonant list above. The unique all-target
allocation gives the determinant with $r$ undifferentiated anchors
and last column $D_Q^mF[b_1^{(k)},\ldots,b_m^{(k)}]$. For any
other allocation the target list consists of label $m$ together
with a \emph{proper} subset of $1,\ldots,m-1$. It is nonempty
and proper in the full minimally resonant list, and every
nonempty subset has nonzero frequency sum. Its column is thus
$O(k^{-H_*})$ for each fixed $H_*>0$, regardless of how the
other labels are distributed. Each differentiated anchor
column is uniformly $O(1)$ by \eqref{eq:double-bound}, with
fixed $a_j$ and $\norm{b_\ell^{(k)}}_\infty=\norm{\chi_\ell}_\infty$.
An anchor can itself have a zero frequency or resonant sublist;
no high-frequency expansion of an anchor column is needed.
Hadamard's determinant inequality for complex columns bounds
each of the other $(r+1)^{m-1}-1$ terms by $O(k^{-H_*})$.
The all-target determinant must therefore be superalgebraically
small as well. Multiply by $k^{2(m-1)}$, choose
$H_*>2(m-1)$, and take the full resonant limit. The positive
coefficient $T^2 C_m$ can be cancelled, giving
\[
 \det P_{I,t}[U,V_m(\varphi)]=0
 \quad(m\ge2,\ t\notin I),
\]
where any real smooth compact $\varphi$ is realized by taking
$\chi_1=\varphi$ and the other $\chi_j$ equal to one on its
support and compactly supported. At $m=1$ the same identity is
direct from $V_1(\varphi)=-T^{-2}H_\varphi$ and
\eqref{eq:all-minor}. For each extra row,
\[
 \det P_{I,t}[U,v]=\det(U_I)\big[v_t-U_t(U_I)^{-1}v_I\big].
\]
It follows for all rows simultaneously that
\begin{equation}\label{eq:all-moment}
 V_m(\varphi)=U(U_I)^{-1}(V_m(\varphi))_I\in\operatorname{im}U,
 \qquad m\ge1 .
\end{equation}
The same anchor space contains all positive time-power moments,
rather than separate rank-one relations for separate pairs.
\end{proof}

\begin{proof}[Curvature column and exact nonlinear alias]
On the one-sided window assumed in Theorem~\ref{th:double-alias},
$A$ is strictly monotone. Indeed $R'(t_0)\ne0$ implies that some
one of $a'(t_0),a''(t_0),a'''(t_0)$ is nonzero. If the first
nonzero is the first, its sign persists; in the other cases the
Taylor expansion of $a'(t_0+h)$ has nonzero leading term
$h a''(t_0)$ or $h^2a'''(t_0)/2$ for small positive $h$.
Since $a>0$, monotonicity follows, and its inverse on the compact
range of $A$ is continuous (no lower bound on the derivative
at the endpoint is needed). Therefore $R_s=\rho(A(s))$ for
continuous real $\rho$. Take real polynomials $P_\ell$ converging
uniformly to $\rho$ on that range. Choose compact smooth $\varphi$
equal to one on the union of the bounded spatial supports of the
finitely many $wp_i$. Equation~\eqref{eq:all-moment} implies
\[
 \left(\int_\Omega A P_\ell(A)wp_i\right)_i\in\operatorname{im}U,
\]
because $A P_\ell(A)$ uses only positive powers of $A$.
The vector converges to $\left(\int_\Omega A R_s wp_i\right)_i$;
the error norm is at most
$\norm A_\infty\norm{P_\ell(A)-R_s}_\infty
\norm w_2(\sum_i\norm{p_i}_2^2)^{1/2}$.
The finite-dimensional column space is closed. By
\eqref{eq:double-first}, $D_cF\in\operatorname{im}D_QF$.
No joint polynomial-order/frequency limit or condition on the
coefficients of $P_\ell$ is needed; each moment is already an
exact identity. As the chosen maximal-rank point was arbitrary,
this holds at every such point. If $r=N$ it holds automatically.
If $r=0$, all first static derivatives vanish identically on the
interior and consequently so do all mixed derivatives; the
same full resonance and the first derivative at $m=1$ give
$V_m(\varphi)=0$ for every $m$. The identical polynomial argument
gives $D_cF=0$ everywhere, so the connected legal $c$ interval at
fixed $Q$ has constant output.

If $r>0$, at the chosen regular point $(c_*,Q_*)$ use the real
finite slice $(c_*+\delta,Q_*+\sum_j z_j a_j)$ with strict legal
margins. The selected $r$ outputs have invertible $z$
Jacobian $U_I$, so the analytic IFT gives real analytic $z(\delta)$,
$z(0)=0$, keeping $F_I$ fixed. Shrink the interval so the same
anchor minor remains nonsingular, hence rank is exactly $r$ at
every slice point by maximality. At each point the curvature
column belongs to its current anchor space; the derivative of
the full vector along the curve lies in this space and its
selected $r$ rows are zero. Row projection to $I$ is injective
on the current anchor space, so the entire derivative is zero.
Integration gives exact equality of \emph{all} N outputs along
one and the same nonlinear curve. For a sufficiently small
nonzero $\delta$ choose
$|\delta|<C_0-|c_*|$ and
$\sum_j|z_j(\delta)|\norm{a_j}_\infty<M-\norm{Q_*}_\infty$.
Both models are legal, real, smooth and static, and the fixed
source/tests and their actual normalization are unchanged.
This proves the theorem, also in the trivial all-zero rank case.
\end{proof}

\paragraph{Bounded measurable static nuisances.}
The original smooth prior already supplies aliases in a larger class
allowing arbitrary bounded real measurable $Q$. The inclusion
statement also passes to maximal-rank rough backgrounds.
For strict interior $Q\in L^\infty$, let $Q_j$ be its nonnegative
smooth approximate-identity convolutions, with
$\norm{Q_j}_\infty\le\norm Q_\infty$ and $Q_j\to Q$ almost everywhere.
The corresponding multiplication operators converge strongly on
$L^2$ by dominated convergence. The Volterra inverse norms are
bounded uniformly on their coefficient ball. The exact resolvent
identity, e.g. $(G_j-G)v=-G_j(W_j-W)Gv$, and its adjoint give
strong convergence of $G_j,G_j^*$. Hence $w_j\to w$, $p_{i,j}\to p_i$
in $L^2$, yielding convergence of each fixed compact smooth anchor
column and curvature column by the first variation formulas.
The rank on all bounded directions equals the rank on compact
smooth directions, since annihilation of the latter implies
distributional vanishing of the corresponding $L^1$ spatial kernel.
Any nonzero rough minor remains nonzero at smooth approximants,
so maximal ranks agree. At a rough maximal-rank point keep real
anchors with an invertible minor. The inclusion
$D_cF_j=U_j(U_{I,j})^{-1}(D_cF_j)_I$ passes to the limit;
rank zero passes in the same way. The real finite-slice IFT
works with this rough background by the bounded multiplier
resolvent series, without applying the smooth high-frequency
parametrix to a rough potential.

The complete delayed response still has the earlier sharp positive
separation; this theorem concerns no \emph{fixed finite scalar
compression}, however large, that exactly identifies all couplings.
It does not negate the target-gap-dependent finite sufficient menus,
nor quantify an alias gap uniformly in menu cardinality or design.
No adaptive menu, noisy minimax, wider-window or experimental
detector theorem follows. The companion independent exact
diagnostics check all 82,194 labeled derivative allocations for the
stated finite range and the resonant coefficients via subset
recursion; the analytical argument establishes the arbitrary-order
and arbitrary-rank quantifiers.

\section{Discussion and reproducibility}
The two sharp fixed-coupling laws isolate the operational importance of temporal access. The symmetry-assisted construction quietly changes the measurement budget from one response to two swapped responses, preserving a small geometric odd signal while cancelling an exactly even nuisance remainder. The rich-access weak-coupling precision order is sharp even with one strictly earlier fixed source. At fixed sufficiently small $T$ every one-scalar delayed menu is nonidentifying even on constant static potentials, and generically the same is true for any finite size. For every pair of fixed tests the new all-order static-variation argument also gives exact aliases at sufficiently small fixed windows. It uses the actual retarded inverse with an explicit residual, moment density from continuous curvature factorization through the squared scale factor, and nonlinear rank-reduced continuation. Theorem~\ref{th:all-finite} resolves persistent deficient rank for every finite fixed scalar menu via differentiated maximal minors, proper-sublist nonresonance and simultaneous exact nonlinear continuation. There is no fixed finite cardinality giving exact identification on the stated class. No menu-independent alias gap is proved; optimal gap-dependent menu complexity, adaptive noiseless menus and noisy query-count lower bounds remain open. Further open questions concern spatially non-FLRW metric uncertainties, finite source peak and detector calibration, and statistical or hardware feasibility. No state-sampling or physical detector assertion beyond calibrated linear response is made. The accompanying scripts check exact moments, curvature jets, cancellation identities and the resonant prefix coefficients; analytic operator arguments establish the stated uniform bounds.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}